\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=3cm]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Extending G\^ateaux smooth norms from l1},
  pdfsubject={Banach space theory},pdfauthor={Samir Hamad}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\begin{document}

\title[Extending G\^ateaux smooth norms from $\ell_1$]
{Extending G\^ateaux smooth norms from $\ell_1$}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{20 December 2026}

\begin{abstract}
We propose a proof that every equivalent G\^ateaux smooth norm on
$\ell_1$ extends to an equivalent G\^ateaux smooth norm on every
separable Banach space containing it. In particular, this extension
property does not characterize $c_0$ up to isomorphism.
\end{abstract}

\maketitle

\section{Introduction}

We say that a norm $p$ on a Banach space $X$ is \emph{smooth} if it is
G\^ateaux differentiable at every $x\in X\setminus\{0\}$. In the complex
case, differentiability is understood on the underlying real space.
We consider the following question (see \cite[Problem~128, p.~64]{GMZ}).
Suppose that $X$ is a separable infinite-dimensional Banach space and
that, whenever $Z$ is a separable Banach space containing $X$, every
equivalent smooth norm on $X$ extends to an equivalent smooth norm on
$Z$. Must $X$ be isomorphic to $c_0$?

It is easy to see that $c_0$ has this property. Indeed, if $X$ is
isomorphic to $c_0$, then by Sobczyk's theorem there is a bounded
projection $P$ of $Z$ onto $X$. Given an equivalent smooth norm $p$
on $X$, choose an equivalent smooth norm $q$ on the separable space
$\ker P$. Then
\[
 z\longmapsto \big(p(Pz)^2+q(z-Pz)^2\big)^{1/2}
\]
is the required extension, since the square of a smooth norm is also
differentiable at the origin.

We propose a negative answer to the question.

\begin{theorem}\label{main}
Let $Z$ be a separable real or complex Banach space and let $X$ be a
closed subspace of $Z$ isomorphic to $\ell_1$. Then every equivalent
G\^ateaux smooth norm on $X$ extends to an equivalent G\^ateaux smooth
norm on $Z$.
\end{theorem}

Indeed, $\ell_1$ is not isomorphic to $c_0$, since $\ell_1^*=\ell_\infty$
is nonseparable whereas $c_0^*=\ell_1$ is separable.

The proof uses a theorem of Kalton \cite[Corollary~10.2]{Kalton} on
extensions of operators with values in $C(K)$. We apply it to the
canonical evaluation map associated with the given norm $p$. This
gives an equivalent norm on $Z$ which agrees with $p$ on $X$ and is
differentiable in all directions of $Z$ at each nonzero point of $X$.
To obtain differentiability at the remaining points, we average over
linear perturbations of the identity which fix $X$ pointwise.

Throughout the paper $\|\cdot\|$ denotes the original norm. We work
over the reals until the last part of the proof of Theorem~\ref{main}.

\section{Smoothing a norm without changing its restriction}\label{sec:smoothing}

For an equivalent norm $r$ on $Z$, $y,h\in Z$ and $t>0$, put
\[
 \Delta_r(y,h,t)=\frac{r(y+th)+r(y-th)-2r(y)}{t}.
\]
We have
\begin{equation}\label{bounds}
 0\le\Delta_r(y,h,t)\le 2r(h),\qquad
 |\Delta_r(y,h,t)-\Delta_r(y,k,t)|\le 2r(h-k).
\end{equation}
Recall that $r$ is G\^ateaux differentiable at $y\ne0$ if and only if
\begin{equation}\label{criterion}
 \lim_{t\downarrow0}\Delta_r(y,h,t)=0\qquad(h\in Z).
\end{equation}
Necessity follows immediately from the definition. Conversely, choose
$u\in Z^*$ with $u(y)=r(y)$ and $|u(v)|\le r(v)$ for all $v\in Z$. Then
\[
 0\le\frac{r(y+th)-r(y)}{t}-u(h)\le\Delta_r(y,h,t).
\]
Applying this to $h$ and $-h$ gives $Dr(y)=u$. By \eqref{bounds} and
the identity $\Delta_r(y,ah,t)=a\Delta_r(y,h,at)$ for $a>0$, it
suffices to check \eqref{criterion} for $h$ in a dense subset of $S_Z$.

\begin{lemma}\label{smoothing}
Let $X$ be a closed subspace of a separable real Banach space $Z$.
Suppose that $r$ is an equivalent norm on $Z$ which is G\^ateaux
differentiable at every point of $X\setminus\{0\}$. Then there is an
equivalent smooth norm $N$ on $Z$ such that $N|_X=r|_X$.
\end{lemma}

\begin{proof}
We may assume that $X\ne Z$. Choose a dense sequence $(v_j)_{j\ge1}$
in $S_Z$ and a sequence $(\varphi_i)_{i\ge1}$ in $B_{Z^*}$ such that
$X=\bigcap_{i\ge1}\ker\varphi_i$. To obtain the latter, take a dense sequence $(b_i)$ in $S_{Z/X}$ and
choose $g_i\in S_{(Z/X)^*}$ with $g_i(b_i)=1$. For each $b\in S_{Z/X}$
there is an $i$ with $\|b-b_i\|<1/2$, whence $g_i(b)>1/2$. Thus we
can take $\varphi_i(z)=g_i(z+X)$.

Let $\Omega=[-1,1]^{\N\times\N}$ be endowed with the product of the
normalized Lebesgue measures. For $\omega=(\omega_{ij})\in\Omega$ put
\begin{equation}\label{average}
 A_\omega z=z+\sum_{i,j\ge1}2^{-i-j-1}\omega_{ij}\varphi_i(z)v_j,
 \qquad N(z)=\E_\omega r(A_\omega z).
\end{equation}
The series converges in operator norm uniformly in $\omega$. In
particular, $\omega\mapsto A_\omega$ is continuous for the product
topology. We have $A_\omega x=x$ for $x\in X$ and
$\|A_\omega-I\|\le1/2$. Hence $N$ is a norm, $N|_X=r|_X$ and, if
$c\|\cdot\|\le r\le C\|\cdot\|$, then
\[
 \frac c2\|z\|\le N(z)\le\frac{3C}{2}\|z\|\qquad(z\in Z).
\]

Fix $z\in Z\setminus X$ and choose $i$ with $\varphi_i(z)\ne0$.
We claim that $r$ is G\^ateaux differentiable at $A_\omega z$ for
almost every $\omega$. To see this, fix $j$ and keep all coordinates
of $\omega$ except $\omega_{ij}$ fixed. As a function of this last
coordinate, $r(A_\omega z)$ has the form
\[
 s\longmapsto r(w+\lambda s v_j),\qquad
 \lambda=2^{-i-j-1}\varphi_i(z)\ne0,
\]
where $w$ is independent of $s$. This convex function is differentiable
almost everywhere on $(-1,1)$. Since $\lambda\ne0$, Fubini's theorem
gives
\[
 \lim_{t\downarrow0}\Delta_r(A_\omega z,v_j,t)=0
 \qquad\text{for almost every }\omega.
\]
The event in question is measurable, since by convexity the quotient
is nondecreasing in $t>0$ and we may take $t=1/n$. Taking the
intersection over all $j$ and using \eqref{criterion} proves the claim.

If $z\in X\setminus\{0\}$, then $r$ is differentiable at $A_\omega z=z$
for every $\omega$. Thus for each fixed $z\ne0$, outside a null set
depending on $z$, condition \eqref{criterion} holds at $A_\omega z$
in every direction. In particular, we may use the direction $A_\omega h$.
By \eqref{bounds} and \eqref{average}, for each $h\in Z$ we obtain
\[
 \Delta_N(z,h,t)=\E_\omega\Delta_r(A_\omega z,A_\omega h,t)
 \longrightarrow0\qquad(t\downarrow0)
\]
by dominated convergence, since the integrand is bounded by
$2r(A_\omega h)\le3C\|h\|$. This proves the lemma.
\end{proof}

\section{Extension of smooth norms}\label{sec:extension}

The following proposition gives a sufficient condition for a pair of
spaces $X\subseteq Z$ to have the extension property considered above.

\begin{proposition}\label{evaluation}
Let $X$ be a closed subspace of a separable real Banach space $Z$, and
let $p$ be an equivalent smooth norm on $X$. Endow the dual unit ball
$K=B_{(X,p)^*}$ with the weak$^*$ topology. If the operator
\[
 J:X\longrightarrow C(K),\qquad (Jx)(f)=f(x),
\]
has a bounded linear extension to $Z$, then $p$ has an equivalent
smooth extension to $Z$.
\end{proposition}

\begin{proof}
Choose $a,b>0$ with $a\|x\|\le p(x)\le b\|x\|$ for $x\in X$.
The space $K$ is compact by the Banach--Alaoglu theorem and metrizable
by the separability of $X$. By the Hahn--Banach theorem,
$\|Jx\|_\infty=p(x)$. Let $T_0:Z\to C(K)$ be a bounded linear
extension of $J$ and put
\[
 (Tz)(f)=\tfrac12\big((T_0z)(f)-(T_0z)(-f)\big).
\]
Then $T$ still extends $J$ and $Tz$ is odd for every $z\in Z$. It
follows that
\[
 r(z)=\max\big\{\|Tz\|_\infty,\tfrac a2\|z\|\big\}
\]
is an equivalent norm on $Z$ which agrees with $p$ on $X$.

Fix $x\in X\setminus\{0\}$. Since $\|Tx\|_\infty=p(x)>(a/2)\|x\|$,
we have $r(z)=\max_{f\in K}(Tz)(f)$ in a neighborhood of $x$.
Moreover, $Tx$ has a unique maximizer $f_x$ in $K$. Indeed, if
$f\in K$ satisfies $f(x)=p(x)$, then $p(x+ty)\ge p(x)+tf(y)$ for
all $y\in X$ and $t\in\R$. Letting $t$ tend to zero from both sides
gives $f(y)=Dp(x)[y]$ for all $y\in X$.

Let $h\in Z$ and choose $f_t\in K$ at which $T(x+th)$ attains its
maximum. As $t\to0$, the functions $T(x+th)$ converge uniformly to
$Tx$. Hence every cluster point of $f_t$ maximizes $Tx$, and by
compactness $f_t\to f_x$ in $K$. For all sufficiently small $t$,
\[
 t(Th)(f_x)\le r(x+th)-r(x)\le t(Th)(f_t).
\]
Since $Th\in C(K)$, it follows that $Dr(x)[h]=(Th)(f_x)$. This is
a bounded linear functional of $h$ on $Z$. Lemma~\ref{smoothing}
now gives the desired extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Suppose first that the spaces are real. By Kalton's theorem
\cite[Corollary~10.2, p.~364]{Kalton}, every bounded linear operator
from $\ell_1=c_0^*$ into $C(K)$ extends to any separable Banach space
containing $\ell_1$ isometrically, for every compact metrizable $K$.
We only need a bounded extension. This version holds also for isomorphic
copies of $\ell_1$, as recalled in the appendix. Since the operator $J$
of Proposition~\ref{evaluation} is bounded with respect to the original
norm on $X$, the real case follows from that proposition.

Suppose now that $X$ and $Z$ are complex. Separating real and imaginary
parts gives a real isomorphism of $\ell_1(\C)$ onto $\ell_1(\R)$. Hence
we may apply the real case to obtain an equivalent smooth real norm
$N_0$ on $Z$ extending $p$. Put
\[
 N(z)=\frac1{2\pi}\int_0^{2\pi}N_0(e^{i\theta}z)\,d\theta .
\]
Rotation invariance shows that $N$ is an equivalent complex norm.
For $x\in X$ the integrand is identically $p(x)$. Finally, if $z\ne0$
and $h\in Z$, then
\[
 \Delta_N(z,h,t)=\frac1{2\pi}\int_0^{2\pi}
 \Delta_{N_0}(e^{i\theta}z,e^{i\theta}h,t)\,d\theta
 \longrightarrow0\qquad(t\downarrow0)
\]
by \eqref{bounds} and dominated convergence. This proves the theorem.
\end{proof}

\begin{remark}
To see directly that $\ell_1$ admits an equivalent smooth norm, put
\[
 q(f)^2=\|f\|_\infty^2+\sum_{j\ge1}2^{-j}|f_j|^2
 \qquad(f\in\ell_\infty).
\]
Then $q$ is an equivalent norm and its unit ball $B$ is weak$^*$ compact,
since $q$ is weak$^*$ lower semicontinuous. The second term makes $q^2$
strictly convex. Hence for each $x\ne0$ the maximum in
$p_0(x)=\max_{f\in B}\operatorname{Re} f(x)$ is attained at a unique
point. The argument in Proposition~\ref{evaluation} shows that $p_0$
is an equivalent smooth norm.
\end{remark}

\appendix
\section{Kalton's extension theorem for copies of \texorpdfstring{$\ell_1$}{l1}}\label{sec:kalton}

For completeness we give the special case of Kalton's argument
\cite[Theorem~10.1 and Corollary~10.2]{Kalton} used above.

\begin{proposition}\label{kalton}
Let $X$ be a closed subspace of a separable real Banach space $Z$
and suppose that $X$ is isomorphic to $\ell_1$. If $K$ is a compact
metrizable space, then every bounded linear operator $J:X\to C(K)$
has a bounded linear extension to $Z$.
\end{proposition}

\begin{proof}
Identify $X$ with $\ell_1$ by an isomorphism and choose $M>0$ such
that $\|x\|_1\le M\|x\|$ for $x\in X$. Consider the even convex
functions $\rho$ on $Z$ satisfying $\rho(z)\le M\|z\|$ for $z\in Z$
and $\rho(x)=\|x\|_1$ for $x\in X$. This class contains the function
\[
 z\longmapsto\inf_{x\in X}\big(\|x\|_1+M\|z-x\|\big).
\]
Every member of the class is nonnegative, by convexity and evenness.
The pointwise infimum of each nonempty chain belongs to the class,
so by Zorn's lemma there is a minimal member $\rho$. For $0<\alpha<1$
the function $\rho(\alpha\,\cdot)/\alpha$ belongs to the same class and
is dominated by $\rho$. Minimality gives equality. Thus $\rho$ is
positively homogeneous and hence a seminorm.

Let $(W,|\cdot|)$ be the completion of $Z/\ker\rho$ with the norm
induced by $\rho$, and let $Q:Z\to W$ be the canonical map. This map
is bounded, and its restriction to $(X,\|\cdot\|_1)$ is an isometry.
We identify $X$ with $QX$. If a continuous even convex function on
$W$ is dominated by $|\cdot|$ and agrees with it on $X$, it agrees
with it on $W$. Indeed, compose the function with $Q$ and use the
minimality of $\rho$ and the density of $QZ$ in $W$.

We claim that whenever $(u_n)$ is a coordinatewise null sequence in
$\ell_1$ and $\|u_n\|_1\to d$, we have
\begin{equation}\label{split}
 \lim_n|w+u_n|=|w|+d\qquad(w\in W).
\end{equation}
For $x\in X$ with finite support $D$ we have
\[
 \big|\,\|x+u_n\|_1-\|u_n\|_1-\|x\|_1\,\big|
 \le 2\sum_{j\in D}|u_n(j)|\longrightarrow0.
\]
By approximation, \eqref{split} holds on $X$. From any subsequence
we can pass to a further subsequence along which $|w+u_n|$ converges
for all $w\in W$. Indeed, $W$ is separable, so it suffices to use a
diagonal argument on a countable dense subset and the fact that the
functions are $1$-Lipschitz. Denote the limit by $F(w)$. Then $F$
is convex and $F(w)\le |w|+d$. The continuous even convex function
$w\mapsto \tfrac12\big(F(w)+F(-w)\big)-d$ is dominated by $|\cdot|$ and agrees with it on $X$. By minimality
it coincides with $|\cdot|$ on $W$. Since both $F(w)$ and $F(-w)$
are at most $|w|+d$, they must both equal $|w|+d$. This proves
\eqref{split} for the original sequence.

Let $X\subseteq E\subseteq W$, where $E$ is a subspace with
$\dim(E/X)<\infty$, and let $S:E\to C(K)$ be linear with
$\|S\|\le L<L'$. For $w\in W\setminus E$ put
\[
 g(k)=\sup_{y\in E}\big((Sy)(k)-L'|y-w|\big)\qquad(k\in K).
\]
For every $y\in E$ and $k\in K$ we have
\begin{equation}\label{interval}
 |g(k)-(Sy)(k)|\le L'|y-w|.
\end{equation}
The lower estimate follows from the definition. For the upper estimate,
use $(Sv)(k)-(Sy)(k)\le L'(|v-w|+|w-y|)$ for $v\in E$ and take the
supremum after subtracting $L'|v-w|$. Thus $g$ is finite and lower
semicontinuous.

To prove upper semicontinuity, let $k_n\to k$ in $K$. Pass to a
subsequence along which $g(k_n)$ converges to its upper limit and
choose $y_n\in E$ with $g(k_n)\le(Sy_n)(k_n)-L'|y_n-w|+1/n$.
Since $L'>L$, boundedness of $(y_n)$ follows from
\[
 -L'|w|\le g(k_n)\le (L-L')|y_n|+L'|w|+1/n.
\]
Write $E=X\oplus H$ with $H$ finite dimensional and $y_n=x_n+h_n$
accordingly. Both components are bounded since $X$ is closed. Passing
to a subsequence we may assume that $h_n\to h$ in norm and $x_n\to x$
coordinatewise. By Fatou's lemma, $\|x\|_1\le\liminf_n\|x_n\|_1<\infty$.
Put $y=x+h$ and $u_n=x_n-x$. Passing to a further subsequence we may
assume that $\|u_n\|_1\to d$. Now $y_n=y+u_n+o(1)$ and \eqref{split}
gives $|y_n-w|\to|y-w|+d$. Since $\|Su_n\|_\infty\le L\|u_n\|_1$
and $Sy$ is continuous, we obtain
\[
 \limsup_n g(k_n)\le (Sy)(k)+Ld-L'(|y-w|+d)\le g(k).
\]
It follows that $g\in C(K)$. Define $S'(y+tw)=Sy+tg$ for $y\in E$
and $t\in\R$. For $t\ne0$, applying \eqref{interval} to $-y/t$ gives
\[
 \|Sy+tg\|_\infty\le |t|L'|-y/t-w|=L'|y+tw|.
\]
Consequently $\|S'\|\le L'$.

Since the two norms on $X$ are equivalent, $J$ is bounded also for
$\|\cdot\|_1$. Starting with $J$, we adjoin one at a time the members
of a dense sequence in $W$, omitting those already in the domain.
At the $n$th step we may take the norm bound
$L_n=\|J\|_{\ell_1\to C(K)}+1-2^{-n}$, $n\ge0$. The resulting
operator on the dense union is bounded and thus extends by continuity
to $W$. Composing with $Q$ gives the required extension.
\end{proof}

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author obtained the manuscript
only after an initial request to solve the problem and a series of
follow-up prompts. The author's role was limited to providing these
prompts. The author contributed no original mathematical work or text.

\end{document}